\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{mathtools,amssymb,amsthm}
\usepackage{natbib}
\usepackage{tikz}
\definecolor{sea}{RGB}{14,100,106}
\definecolor{ochre}{RGB}{169,92,16}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\ceil}[1]{\ensuremath{\lceil#1\rceil}}
\newcommand{\floor}[1]{\ensuremath{\lfloor#1\rfloor}}
\def\P{\mathcal{P}}
\def\OPT{\mathrm{opt}}

\title{A Constant-Factor Approximation for the Makespan Multi-Depot Capacitated Vehicle Routing Problem}
\author{Jingyang Zhao\thanks{Kyung Hee University. Email: \texttt{jingyangzhao1020@gmail.com}.}
\and
Mingyu Xiao\thanks{University of Electronic Science and Technology of China. Email: \texttt{myxiao@gmail.com}.}}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We study the multi-depot capacitated vehicle routing problem with a makespan objective on general metric graphs.
Each depot has a specified number of vehicles with the same capacity, and each vehicle can make multiple trips from its own depot.
The goal is to serve all clients while minimizing the maximum total travel cost of a vehicle.
We develop a deterministic polynomial-time constant-factor approximation algorithm for both the splittable and unsplittable cases.
For unit demands and one vehicle per depot, we round any feasible solution of a linear programming relaxation with a constant loss.
Specifically, we split each client's fractional assignment at its median rounded distance to the vehicles.
The far half pays for groups with enough demand, while the near half gives a forest whose edges pay for the remaining groups.
We then combine groups into batches that each fit on one trip and assign the batches to vehicles by bipartite matching.
Finally, we extend the algorithm to arbitrary splittable integer demands, unsplittable demands of at most the vehicle capacity, and arbitrary fleet sizes without violating the fleet or capacity constraints.
\end{abstract}

\section{Introduction}
The vehicle routing problem (VRP) is a classical problem in logistics and combinatorial optimization~\citep{book:toth:BOOK:14}. In the standard capacitated VRP (CVRP), vehicles based at a common depot deliver goods to clients with specified demands. Each vehicle has a limited capacity, and the objective is to minimize the total travel cost of the routes. Distribution systems often operate from multiple depots, each with its own fleet. A vehicle may return to its depot to reload and then make another trip, allowing a limited fleet to serve more demand than it can carry at once. Such multi-trip routing models have been widely studied (see the survey by~\citet{journal:cattaruzza:FOUROR:16}).

For a fixed fleet, total travel cost does not necessarily reflect the time needed to complete all deliveries. If clients are assigned to their nearest depots, some vehicles may need to make many trips while vehicles at other depots remain idle. We study the multi-depot CVRP (MD-CVRP) with a \emph{makespan} objective, in which we minimize the maximum total travel cost incurred by any vehicle. Under identical vehicle speeds and zero service and reloading times, this objective is proportional to the time by which all vehicles have completed their trips and returned to their respective depots.

An instance of the makespan MD-CVRP has an undirected complete graph $G=(V,E)$, where $V=J\cup D$ is the disjoint union of a set $J$ of $n$ clients and a set $D$ of $k$ depots. The travel costs $c:E\to\mathbb{Q}_{\ge0}$ satisfy the triangle inequality. The cost of edge $uv$ is denoted by $c(u,v)$, with $c(v,v)=0$, though distinct vertices may have zero distance. Each client $v\in J$ has demand $q_v\in\mathbb{Z}_{>0}$, and each depot $u\in D$ has $f_u\in\mathbb{Z}_{\ge0}$ vehicles of common capacity $Q\in\mathbb{Z}_{>0}$. We remove depots $u\in D$ with $f_u=0$ and assume $\sum_{u\in D}f_u\ge1$ when $J\ne\emptyset$.

A solution specifies a sequence of trips for each vehicle and the quantity delivered to each client on each trip. Every trip starts and ends at the vehicle's own depot, and the total quantity delivered on the trip is at most $Q$. A vehicle may make any number of trips, reloading only at its own depot between trips. All client demands must be satisfied. For a trip $P$, let $c(P)$ be its total travel cost, counting repeated edge traversals, and let $\P_{u,i}$ be the multiset of trips made by vehicle $i$ at depot $u$. The objective is to minimize the makespan 
\[
\max_{u\in D,\ 1\le i\le f_u}\sum_{P\in\P_{u,i}}c(P).
\]

We consider two variants. In the splittable case, a client's demand may be delivered by several trips, potentially from different depots. In the unsplittable case, each client's entire demand must be delivered on a single trip, so $q_v\le Q$ is necessary for every $v\in J$. When $q_v=1$ for every $v\in J$, the instance belongs to both variants.

To the best of our knowledge, no constant-factor approximation algorithm was previously known for the makespan MD-CVRP. For the unsplittable case, an $O(\log n)$-approximation can be obtained by combining the maximum-coverage framework~\citep{conference:chekuri:APPROX:04} with the constant-factor bicriteria approximation for unsplittable capacitated orienteering of~\citet{journal:martin:ALGO:18}. For a guessed makespan $T\ge\OPT$, each round covers a constant fraction of the remaining clients at a cost of $O(T)$ per vehicle, so $O(\log n)$ rounds suffice. A similar maximum-coverage approach was noted by~\citet{journal:gortz:MOR:16} for the uncapacitated case. 

When all vehicles are based at a common depot, constant-factor approximations are known for both splittable and unsplittable demands with $q_v\le Q$~\citep{journal:gortz:MOR:16,misc:li:arXiv:26}; in fact, their algorithms apply to the more general setting in which vehicles may have different speeds. With multiple depots, the cost of reaching the same clients depends on the vehicle's depot, which must also be considered when assigning clients to vehicles.

If $Q\ge\sum_{v\in J}q_v$, each vehicle can combine its trips into a single tour. This case is related to rooted min--max tree cover, in which each vehicle has a tree rooted at its depot and the objective is to minimize the maximum tree cost. \citet{journal:even:ORL:04} obtained a $4$-approximation for this tree cover problem. A vehicle's tour can be converted into a tree of no greater cost, and doubling each tree produces a tour, yielding an $8$-approximation for this special case.
When $Q$ is smaller, a tree through the assigned clients does not account for repeated returns to the depot. 
Moreover, for unit demands and $Q=1$, direct trips suffice and the problem reduces to unrelated-machine scheduling, where the processing time of a client on a vehicle is twice its distance from the vehicle's depot. The rounding method of~\citet{journal:shmoys:MP:93} yields a $2$-approximation.

\subsection{Our Results}\label{sec:results}
We develop a deterministic polynomial-time constant-factor approximation algorithm for the makespan MD-CVRP on general metric graphs, for both splittable and unsplittable demands. The algorithm allows any number of depots, vehicles at each depot, and vehicle capacity. In the unsplittable case, its guarantee also holds with respect to the splittable optimum.

For $\Gamma=2^{23}$, we obtain makespan at most $\Gamma\OPT$ for unit demands, $(3\Gamma+2)\OPT_{\rm split}$ for arbitrary splittable demands, and $3\Gamma\OPT_{\rm split}$ for unsplittable demands with $q_v\le Q$ for all $v\in J$. Here $\OPT$ and $\OPT_{\rm split}$ denote the optimal makespans for the case under consideration and for the splittable case, respectively. All solutions respect the original fleet sizes and the original capacity on each trip. When the number of vehicles or trips is large, the algorithm represents the schedule compactly by recording repeated trip lists and their multiplicities.

For unit demands and one vehicle per depot, we prove a stronger guarantee relative to a linear programming (LP) relaxation. Given any feasible solution $(x,z,T)$ to~\eqref{lp:routing}, our algorithm constructs a schedule of makespan at most $\Gamma\cdot T$ (Theorem~\ref{thm:unit}). The minimum LP value $T^*$ over the candidate distance thresholds $\tau$ satisfies $T^*\le\OPT$ (Lemma~\ref{lem:lp}).

A vehicle must reach each assigned group from its depot and visit the clients within the group. Charging each client for its distance to the vehicle, scaled by $1/Q$, helps pay for full trips, but for a group with few clients, this charge can be too small to pay for even one visit.

Sections~\ref{sec:groups}--\ref{sec:trips} prove Theorem~\ref{thm:unit} in four steps.
\begin{enumerate}
\item In Section~\ref{sec:groups}, we split each client's fractional assignment at its median rounded distance into a \emph{far half} and a \emph{near half} and decompose the LP solution into short paths for each vehicle.
\item In Section~\ref{sec:forest}, we use the near halves to select paths and build a forest rooted at depots. We charge its edges to nearby vehicles while bounding each vehicle's total charge.
\item In Section~\ref{sec:pieces}, we partition the forest into groups and assign them fractionally to vehicles. The far halves pay for groups with enough demand, whereas the forest pays for the remaining groups.
\item In Section~\ref{sec:trips}, we combine groups into batches, each served by a single trip. We use bipartite matching to assign whole batches to vehicles.
\end{enumerate}
Section~\ref{sec:demands} handles arbitrary fleet sizes and reduces demands bounded by $Q$ to unit demands. 
In the splittable case, where demands may be much larger than $Q$, we first schedule direct trips and then apply this reduction to the residual demands.

\subsection{Related Work}
\paragraph{CVRP.}
For the CVRP, let $\alpha$ be an approximation ratio for the metric traveling salesman problem (TSP). The iterated tour partition (ITP) algorithm of~\citet{journal:haimovich:MOR:85} achieves an $(\alpha+1)$-approximation for splittable demands, and \citet{journal:altinkemer:ORL:87} extended this approach to obtain an $(\alpha+2)$-approximation for unsplittable demands. Subsequent works improved upon these classical bounds: \citet{journal:blauth:MP:23} obtained $(\alpha+1-\varepsilon)$- and $(\alpha+2(1-\varepsilon))$-approximations (with $\varepsilon>1/3000$ for $\alpha=3/2$) for the splittable and unsplittable cases, respectively; for unsplittable demands, \citet{journal:friggstad:MOR:26} achieved an $(\alpha+1+\ln 2+\delta)$-approximation for any constant $\delta>0$; and \citet{misc:zhao:arXiv:26c} further improved this to an expected approximation ratio of approximately $\alpha+1.647$ for general capacity and $\alpha+1.548$ for fixed capacity. For other recent developments, see~\citet{misc:ebert:arXiv:26,misc:zhao:arXiv:26d,misc:wang:arXiv:26}.

For the MD-CVRP, the makespan objective is also called the \emph{min--max} objective. Two other classical objectives in multi-depot routing are \emph{min-sum} (minimizing total travel cost) and \emph{min-latency} (minimizing total or average client arrival time).

\paragraph{Min-sum MD-CVRP.}
When each depot has an unlimited fleet, constant-factor approximations are known for splittable and unsplittable demands~\citep{journal:li:ORSAJC:90}. For improved guarantees, see~\citet{journal:harks:TS:13}, \citet{journal:zhao:TCS:25}, and~\citet{misc:friggstad:arXiv:25}.

\paragraph{Min-latency MD-CVRP.}
For minimizing the total latency of capacitated $k$-tours across multiple depots (with unsplittable demands and trips returning to each vehicle's own depot to reload), \citet{journal:martin:ALGO:18} obtained constant-factor approximation algorithms using capacitated orienteering oracles within the maximum-coverage framework~\citep{conference:chekuri:APPROX:04}. Moreover, their results extend to nonuniform vehicle capacities. 

\section{Preliminaries}\label{sec:preliminaries}
Recall that an instance is given by a complete metric graph $G=(V,E)$ with $V=J\cup D$ ($n=|J|$, $k=|D|$), edge costs $c:E\to\mathbb{Q}_{\ge0}$, client demands $q_v$, depot fleet sizes $f_u$, and common vehicle capacity $Q$. Note that any client $v\in J$ with $\min_{u\in D}c(u,v)=0$ can be served at zero cost by $\ceil{q_v/Q}$ direct trips from a closest depot and removed beforehand. We therefore assume without loss of generality that $J\ne\emptyset$ and $\min_{u\in D}c(u,v)>0$ for every $v\in J$, so every feasible schedule has strictly positive makespan. Moreover, all numerical input data and LP solutions supplied to our rounding procedures are assumed to be rational and encoded in binary.

For a walk $P$, let $c(P)$ denote the total cost of its edges, counted with multiplicity. For a tree or an edge set, $c$ denotes the sum of its edge costs. 
We first focus on the basic case where each client has unit demand and each depot has a single vehicle. Under unit demands, there is always an optimal solution serving each client on a single trip, even if deliveries may be split: viewing the deliveries as a fractional assignment in the bipartite graph between clients $v\in J$ (demand~$1$) and the trips $P$ visiting them (capacity~$Q$), the integrality of bipartite flow~\citep{book:schrijver:BOOK:03} yields an integral assignment on the same edges, and shortcutting each trip to its assigned clients does not increase its cost by the triangle inequality.

\section{From the Routing LP to Short Paths}\label{sec:groups}

The LP gives fractional assignments to vehicles and short paths through clients. We use both to construct groups and pay for their trips.

\subsection{The Routing LP and Tree Packing}\label{sec:lp}

Let $x_{u,v}$ be the fraction of client $v$ assigned to the vehicle at $u$. On the complete graph $(J\cup\{u\},E^u)$, let $z^u_e$ count fractional edge traversals and let $z^u(\delta(S))=\sum_{e\in\delta(S)}z^u_e$ for $S\subseteq J$ denote the total on edges crossing $S$. We write $\delta(v)$ for $\delta(\{v\})$.

To enforce $x_{u,v}>0\Rightarrow 2c(u,v)\le T$ using linear constraints, we impose $x_{u,v}=0$ for $2c(u,v)>\tau$ together with $T\ge\tau$, and solve the LP below for each $\tau\in\{2c(u,v):u\in D,\ v\in J\}$. Let $T^*$ be the minimum value over all feasible thresholds. In particular, every feasible solution satisfies $x_{u,v}>0\Rightarrow 2c(u,v)\le\tau\le T$. Since every $v\in J$ has $\min_{u\in D}c(u,v)>0$, this also implies $T\ge\tau\ge 2\min_{u\in D}c(u,v)>0$.
\begin{equation}\label{lp:routing}
\begin{alignedat}{2}
 \min\quad &T &\quad&\\
 \text{s.t.}\quad &\sum_{u\in D}x_{u,v}=1 && \forall\, v\in J,\\
 &z^u(\delta(v))=2x_{u,v} && \forall\, u\in D,\ v\in J,\\
 &z^u(\delta(S))\ge2x_{u,v} && \forall\, u\in D,\ v\in S\subseteq J,\\
 &\sum_{e\in E^u}c(e)z^u_e\le T && \forall\, u\in D,\\
 &\frac{2}{Q}\sum_{v\in J}c(u,v)x_{u,v}\le T && \forall\, u\in D,\\
 &x_{u,v}=0 && \forall\, u\in D,\ v\in J:\ 2c(u,v)>\tau,\\
 &x,z\ge0,\qquad T\ge\tau. &&
\end{alignedat}
\end{equation}

We recall the following polynomial-time out-arborescence-packing result.

\begin{lemma}[{\citealt[Theorem~3.1 and Appendix~B]{conference:post:SODA:15}}]\label{lem:packing}
Let $H=(V_H,A_H)$ be a directed graph with root $u\in V_H$ and nonnegative integer arc capacities such that every vertex $v\in V_H\setminus\{u\}$ has equal total incoming and outgoing capacity, and let $\lambda_v$ denote the minimum directed $u$--$v$ cut capacity. Given an integer $K\ge1$, we can compute in polynomial time (in the encoding size of $H$ and $K$) polynomially many distinct out-arborescences rooted at $u$ with nonnegative integer multiplicities summing to $K$, such that each arc is used at most its capacity in total and each vertex $v\in V_H\setminus\{u\}$ belongs to at least $\min\{K,\lambda_v\}$ of these out-arborescences (counted with multiplicity).
\end{lemma}

\begin{lemma}[LP lower bound and tree packing]\label{lem:lp}
We can compute $T^*$ in polynomial time, and $T^*\le\OPT$. Given any rational feasible solution $(x,z,T)$ of~\eqref{lp:routing}, we can compute in polynomial time, for each $u\in D$, a distribution on polynomially many trees rooted at $u$ with expected cost at most $T$ and inclusion probability $x_{u,v}$ for each $v\in J$.
\end{lemma}
\begin{proof}
To prove $T^*\le\OPT$, we shortcut each optimal trip to visit its assigned clients once each. For each $u\in D$, we set $x_{u,v}=1$ if $v\in J$ is assigned to $u$ and $x_{u,v}=0$ otherwise, and let $z^u_e$ count the traversals of $e\in E^u$ across all shortcut trips from $u$. Then each client $v\in J$ assigned to $u$ is visited exactly once by one shortcut trip from $u$, contributing two traversals incident to $v$, so $z^u(\delta(v))=2x_{u,v}$. For every $S\subseteq J$ containing a client $v$ assigned to $u$, each trip from $u$ visiting $v$ crosses $\delta(S)$ at least twice (counting traversals with multiplicity), so $z^u(\delta(S))\ge 2x_{u,v}$. A trip $P$ from $u$ serving a set $S\subseteq J$ of size $|S|\le Q$ satisfies $2c(u,v)\le c(P)$ for every $v\in S$, so $\frac{2}{Q}\sum_{v\in S}c(u,v)\le c(P)$. Summing over all trips from $u$ gives $\frac{2}{Q}\sum_{v\in J}c(u,v)x_{u,v}\le\OPT$ and $\sum_{e\in E^u}c(e)z^u_e\le\OPT$. Taking $\tau=\max\{2c(u,v):x_{u,v}=1\}\le\OPT$ therefore proves $T^*\le\OPT$. There are at most $|D||J|=kn$ thresholds, and for each $(u,v)\in D\times J$, a cut constraint for $(u,v)$ is violated exactly when the minimum $u$--$v$ cut in $(J\cup\{u\},E^u)$, with edge capacities $z^u_e$, has capacity less than $2x_{u,v}$, so the ellipsoid method applies.

Now fix any feasible $(x,z,T)$. For each $u\in D$, replace each edge $e\in E^u$ by two opposite arcs of capacity $z^u_e/2$ and cost $c(e)$ each. At each $v\in J$, the total incoming and outgoing arc capacities are equal: $z^u(\delta(v))/2=x_{u,v}$. For every $S\subseteq J$ containing $v$, the arcs entering $S$ have capacity $z^u(\delta(S))/2\ge x_{u,v}$, with equality for $S=\{v\}$, so the directed minimum $u$--$v$ cut has value $x_{u,v}$. We then choose a common denominator $K$ such that $Kz^u_e/2\in\mathbb{Z}$ for every $e\in E^u$ (which can be chosen with encoding length polynomial in that of the LP solution), scale all arc capacities by $K$ (so each $v\in J$ has minimum cut capacity $\lambda_v=Kx_{u,v}$ and incoming capacity $Kx_{u,v}$), and apply Lemma~\ref{lem:packing}. Since $x_{u,v}\ge0$ and $\sum_{u\in D}x_{u,v}=1$, we have $x_{u,v}\le1$, so $\min\{K,\lambda_v\}=Kx_{u,v}$. Thus, the number of packed out-arborescences containing $v$ is at least $Kx_{u,v}$ and at most its scaled incoming capacity $Kx_{u,v}$, and hence equals $Kx_{u,v}$. Ignoring arc directions and dividing the multiplicities by $K$ gives the claimed distribution on polynomially many trees rooted at $u$. Since each edge $e\in E^u$ corresponds to two arcs of capacity $z^u_e/2$ and cost $c(e)$, the expected tree cost is at most $\sum_{e\in E^u}c(e)\cdot 2(z^u_e/2)=\sum_{e\in E^u}c(e)z^u_e\le T$.
\end{proof}

Throughout the rounding, fix any feasible solution $(x,z,T)$ of~\eqref{lp:routing}.

\subsection{Distance Scales and Median Radii}\label{sec:distances}

Let $\rho(v)=\min_{u\in D}c(u,v)$. Since $\sum_{u\in D}x_{u,v}=1$, some $u\in D$ has $x_{u,v}>0$, giving $0<\rho(v)\le c(u,v)\le\tau/2\le T/2$. Hence each client belongs to a unique scale $a=T2^{-p}$, where $p=\ceil{\log_2(T/\rho(v))}\ge1$, satisfying $a\le\rho(v)<2a$. For such a client and each $u\in D$ with $x_{u,v}>0$, we have $a\le\rho(v)\le c(u,v)\le\tau/2\le T/2<T$. Let $r_{u,v}$ be the first radius strictly larger than $c(u,v)$ among the $p$ values $2a,4a,\ldots,T$. Then $r_{u,v}$ is well defined and satisfies
\[
 r_{u,v}/2\le c(u,v)<r_{u,v}\le T.
\]
For each client $v$, lay out the fractions $x_{u,v}$ on $[0,1]$ in nonincreasing order of $r_{u,v}$. Let $d_v$ be the radius immediately to the left of the midpoint $1/2$, splitting any fraction crossing it. In particular, $2a\le d_v\le T$. Because $r_{u,v}/2\le c(u,v)<r_{u,v}$, on the \emph{far half} $[0,1/2)$ we have $r_{u,v}\ge d_v$ and hence $c(u,v)\ge d_v/2$, while on the \emph{near half} $[1/2,1]$ we have $r_{u,v}\le d_v$ and hence $c(u,v)<d_v$. Each half has length $1/2$, so doubling its interval lengths gives a distribution over vehicles in which each $u$ has weight at most $2x_{u,v}$.

We seek groups $S$ of size $m_S=|S|\le Q$ clients at scale $a$, each visited by a path of cost at most $g_S=6a$ from a depot $z_S\in D$. If vehicle $u$ receives fraction $y_{u,S}$ of $S$, its budget is
\begin{equation}\label{eq:budget}
 B_u=\sum_S y_{u,S}\left(2g_S+\frac{m_S}{Q}c(u,z_S)\right).
\end{equation}
Here $2g_S$ pays for traversing the group path in both directions, and the second term covers a share of the distance from $u$ to $z_S$. In Section~\ref{sec:trips}, we combine groups so that these shares suffice.

Let $d(S)=\min_{v\in S}d_v$ for a nonempty group $S$ at scale $a$; since $2a\le d_v\le T$ for every $v\in S$, we have $2a\le d(S)\le T$. The following distinction determines how we pay for $S$.

\smallskip\noindent
\textbf{Small groups} ($m_Sd(S)<Qa$). The distance bound may be too small to pay for the path. We use the near halves to build a forest in Section~\ref{sec:forest} and reserve edge costs for these groups in Lemma~\ref{lem:cut}.

\smallskip\noindent
\textbf{Large groups} ($m_Sd(S)\ge Qa$). The far halves provide enough distance cost in~\eqref{lp:routing} to pay both terms (Lemma~\ref{lem:budget}).

\subsection{Paths with a Common Rounded Distance}\label{sec:lists}

A short path of vehicle $u$ lists clients with the same $r_{u,v}$, possibly with different $d_v$. The path need not start at $u$.

\begin{lemma}[Short paths at each scale]\label{lem:sweep}
For every vehicle $u$ we can compute weighted paths of clients, each at one scale $a$, of length at most $a$, with a common value of $r_{u,v}$ along each path. Writing $w_P$ for the weight of a path $P$ of $u$, we have $\sum_{P\ni v}w_P=x_{u,v}$ for every $v\in J$. Let $\mu_{u,a}=\sum_{P\text{ at scale }a}w_P$, where the sum is over paths of $u$ at scale $a$. Then $\sum_a a\mu_{u,a}\le28T$.
\end{lemma}
\begin{proof}
First, we discard zero-weight trees. For each remaining tree rooted at $u$, we double it into an Eulerian tour starting and ending at $u$, and mark one visit to each client $v$ in the tree (its positive inclusion probability implies $x_{u,v}>0$, so $r_{u,v}$ is defined). We repeatedly partition the remaining marks into blocks: if the first remaining mark $v_0$ has scale $b$, we take the longest block of consecutive remaining marks starting at $v_0$ whose subwalk from $v_0$ has length at most $b/2$. We charge each block to the tour segment from its first mark $v_0$ to the first mark of the next block; by maximality, this segment has length more than $b/2$. For the last block, we charge the remainder of the tour from $v_0$ back to $u$, which costs at least $c(u,v_0)\ge\rho(v_0)\ge b>b/2$. Note that these charged segments are disjoint except at their endpoints.

For every client $v$ in the block, the triangle inequality gives $\rho(v)\le c(v,v_0)+\rho(v_0)$ (and symmetrically $\rho(v_0)\le c(v,v_0)+\rho(v)$), so $|\rho(v)-\rho(v_0)|\le c(v,v_0)\le b/2$; since $b\le\rho(v_0)<2b$, we have $b/2\le\rho(v)<5b/2<4b$, and thus the scales in a block belong to $\{b/2,b,2b\}$. Within any fixed scale $a\in\{b/2,b,2b\}$, any two clients $v,v'$ in the block satisfy $c(u,v),c(u,v')\ge a$ and $|c(u,v)-c(u,v')|\le c(v,v')\le b/2\le a$. If $r_{u,v}\ge 4r_{u,v'}$, then $c(u,v)\ge r_{u,v}/2\ge 2r_{u,v'}>2c(u,v')$, forcing $c(u,v)-c(u,v')>c(u,v')\ge a$, a contradiction. Since the candidate radii at scale $a$ belong to $\{2a,4a,\ldots,T\}$, among any three distinct radii the largest is at least four times the smallest; hence at most two radii $r_{u,v}$ occur. Next, for each nonempty pair of scale $a$ and radius $r_{u,v}$ in the block, we shortcut the corresponding marks in order. By the triangle inequality, this gives a path of length at most $b/2\le a$ (as $a\in\{b/2,b,2b\}$). We then give each resulting path $P$ weight $w_P$ equal to the probability of the tree that produced it (counting identical paths with multiplicity). Every marked client $v$ in a tree appears in exactly one path of that tree, so the paths of $u$ containing $v$ have total weight equal to the tree inclusion probability $x_{u,v}$ (Lemma~\ref{lem:lp}). Since each block contains at most two radii for each of the at most three scales $a\in\{b/2,b,2b\}$, the sum of path scales in a block is at most $2(b/2+b+2b)=7b$. For a fixed tree, let $a(P)$ be the scale of each path $P$ produced from its tour. Because each block accounts for tour length at least $b/2$ (with $7b=14(b/2)$) and the charged tour segments are disjoint, $\sum_P a(P)$ is at most $14$ times the tour length. Taking expectations over the tree distribution for $u$ (whose expected tour length is at most $2T$ by Lemma~\ref{lem:lp}) yields $\sum_a a\mu_{u,a}\le14\cdot2T=28T$.
\end{proof}

\section{A Forest for Small Groups}\label{sec:forest}

Fix a scale $a=T2^{-p}$. For each client $v$, we want the edges on its path to a depot to be paid for by vehicles close to those edges, where closeness is measured in terms of $d_v$. A charge divides an edge's cost into nonnegative amounts assigned to vehicles. We orient edges toward the root and call the starting vertex of an edge its tail.

The coefficient of $a\mu_{u,a}$ in our bound must be independent of $p$ to use Lemma~\ref{lem:sweep} across scales. An additive term of order $ap^2$ is affordable since $\sum_{p\ge1}p^2 2^{-p}=6$. Write
\[
 A=3a,\qquad \mu_u=\mu_{u,a},\qquad h_u=h_{u,a}=\ceil{\mu_u}+p^2.
\]
Here the ceiling gives an integer upper bound on $\mu_u$, while the term $p^2$ covers the error from selecting paths across $p$ radii in Section~\ref{sec:choice}. Since $\ceil{\mu_{u,a}}\le\mu_{u,a}+1$ and $\sum_{p\ge1}2^{-p}=1$, Lemma~\ref{lem:sweep} gives, for each vehicle $u$,
\begin{equation}\label{eq:allowance}
 \sum_a a h_{u,a}\le 28T+T\sum_{p\ge1}(1+p^2)2^{-p}=35T.
\end{equation}

\begin{lemma}[Forest with local charges]\label{lem:forest}
We can construct a forest spanning the clients at scale $a$, rooted at depots, with $c(e)<2a$ for every edge $e$. The total charge $W_{u,a}$ to each vehicle $u$ is at most $80Ah_u$. If $u$ pays a positive charge for an edge with tail $x$ on the path from $v$ to its root, then $c(u,x)\le 5d_v$.
\end{lemma}

Section~\ref{sec:mst} bounds the cost of tree edges leaving clients on a short path. We use this bound to build the forest in stages (Section~\ref{sec:stages}) and select paths (Section~\ref{sec:choice}). Section~\ref{sec:pass} proves Lemma~\ref{lem:forest} by transferring and summing the charges.

\subsection{An Exchange Bound for Minimum Spanning Trees}\label{sec:mst}

For any set of clients at this scale, we add a root $o$ with edges $vo$ of cost $\rho(v)$, compute a minimum spanning tree (MST), and orient it toward $o$. Let $w_v$ be the cost of the outgoing edge at $v$. Thus $w_v<2a$ for every $v$: otherwise replacing the outgoing edge of $v$ by $vo$ (of cost $\rho(v)<2a$) would reconnect the cut at strictly smaller cost.

\begin{lemma}[MST exchange bound]\label{lem:exchange}
For any short path $P$ of Lemma~\ref{lem:sweep} and any subset $X$ of its clients in this MST, $\sum_{v\in X}w_v\le A$.
\end{lemma}
\begin{proof}
Deleting the $|X|$ outgoing edges of $X$ creates $|X|+1$ components; since the MST is oriented toward $o$ and each vertex in $X$ loses its unique outgoing edge, each resulting component contains exactly one vertex of $X\cup\{o\}$. For nonempty $X$, write $X=\{v_1,\ldots,v_m\}$ in order along $P$; the edges $ov_1,v_1v_2,\ldots,v_{m-1}v_m$ reconnect these components at total cost $\rho(v_1)+\sum_{j=1}^{m-1}c(v_j,v_{j+1})<2a+c(P)\le 2a+a=A$. By minimality of the MST, we obtain $\sum_{v\in X}w_v\le A$.
\end{proof}

A separate MST for each median radius $d_v$ would keep all radii equal along a path to the root. However, a short path $P$ may meet all $p$ trees corresponding to $2a,4a,\ldots,T$; applying Lemma~\ref{lem:exchange} separately to the clients of $P$ in each tree yields a total bound of at most $pA$. We use the fact that all clients on a short path of vehicle $u$ have the same radius $r_{u,v}$ with respect to $u$, even when their median radii differ. By giving the clients reached by one selection this common radius, we can apply Lemma~\ref{lem:exchange} just once for that selection in the next stage.

\subsection{Building the Forest in Stages}\label{sec:stages}

Initially all clients $v$ at scale $a$ are active, with current radii $R_v=d_v\in\{2a,4a,\ldots,T\}$. Each stage builds temporary trees and selects short paths. A client missed by the selections keeps its outgoing edge permanently, whereas a reached client $v$ discards its edge and takes the radius $r_{u,v}$ of the first vehicle $u$ to reach it.

\paragraph{Reserving fractions for later stages.}
A very close vehicle may have only a tiny fraction of $v$'s assignment. If it reaches $v$ early, the total fraction within the new radius may be too small for the next stage. We therefore reserve part of the assignment for each stage in advance.

Let $s_0$ be the smallest power of two strictly greater than $p$ (so $p<s_0\le 2p$ and $s_0\ge 2$). The stages run in the order $s=s_0,s_0/2,\ldots,2$. Starting at the midpoint of each client's interval, at stage $s$ use the slice $[1/2+1/(2s)-1/(2s_0),\,1/2+1/s-1/(2s_0))$, which has length $1/(2s)$. They fit in $[1/2,1]$ since $\sum_s \frac{1}{2s}=\frac{1}{2}(1-\frac{1}{s_0})<\frac{1}{2}$. A vehicle $u$ is eligible for $v$ if its fraction overlaps the current slice in positive length (in particular, $x_{u,v}>0$, so $r_{u,v}$ is defined). Because the slices move rightward and the fractions on $[0,1]$ are ordered by nonincreasing $r_{u,v}$, every eligible $u$ satisfies $r_{u,v}\le R_v$: in stage $s_0$ we have $r_{u,v}\le d_v=R_v$, and in each later stage $s$ we have $r_{u,v}\le r_{u',v}=R_v$, where $u'$ is the vehicle that reached $v$ in stage $2s$.

Figure~\ref{fig:slices} shows how the two stages for $p=3$ use the near half.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=42pt,y=1pt,font=\small,inner sep=1pt]
  \node[anchor=east] at (-.12,27) {Radius};
  \node[anchor=east] at (-.12,9) {Use};
  \fill[black!5] (0,18) rectangle (8,36);
  \fill[ochre!14] (0,0) rectangle (4,18);
  \fill[sea!22] (4,0) rectangle (5,18);
  \fill[sea!10] (5,0) rectangle (7,18);
  \draw[black!65] (0,0) rectangle (8,36) (0,18)--(8,18) (2,18)--(2,36)
    (5,0)--(5,36) (7,0)--(7,18);
  \node at (1,27) {$8a$};
  \node at (3.5,27) {$4a$};
  \node at (6.5,27) {$2a$};
  \node at (2,9) {Large groups};
  \node at (4.5,9) {$s=4$};
  \node at (6,9) {$s=2$};
  \node at (7.5,9) {Unused};
  \draw[black!75,line width=.8pt,densely dashed] (4,-3)--(4,41);
  \draw[ochre,semithick] (0,39)--(0,42)--(3.93,42);
  \draw[sea,semithick] (4.07,42)--(8,42)--(8,39);
  \node at (2,50) {Far half};
  \node at (6,50) {Near half};
  \foreach \x/\b in {0/0,2/{1/4},4/{1/2},5/{5/8},7/{7/8},8/1}{
    \draw[black!60] (\x,0)--(\x,-3);
    \node at (\x,-10) {$\b$};
  }
\end{tikzpicture}
\caption{For $p=3$, the midpoint lies in the block of radius $4a$, so $d_v=4a$. Stages $4$ and $2$ use lengths $1/8$ and $1/4$ of the unit interval. The last $1/8$ is unused.}
\label{fig:slices}
\end{figure}

\paragraph{Two passes per stage.}
In each pass, each $u$ with $\mu_u>0$ selects $N_u=s^4h_u$ paths, allowing repetitions. (If $\mu_u=0$, then $\sum_{P\ni v}w_P=x_{u,v}=0$ for every $v$ at this scale, so $u$ is not eligible for any such client and has no slice share to cover.) Since $h_u=\ceil{\mu_u}+p^2\ge\mu_u$, the selection count and slice length give
\[
 \frac{N_u}{\mu_u}\cdot\frac{1}{2s}=\frac{s^4h_u}{2s\mu_u}\ge\frac{s^3}{2}.
\]
This lets one pass multiply the old charges by $2/s^3$, up to an additive error (Lemma~\ref{lem:pass}). The preceding stage leaves charges of order $s^4Ah_u$, so two passes reduce this term to order $(2/s^3)^2\cdot s^4Ah_u=4Ah_u/s^2$, which we can sum over $s=2,4,\ldots$.

\paragraph{Steps at stage $s$.}
Start with all active clients unreached.
\begin{enumerate}
\item Compute an MST (with auxiliary root $o$, as in Section~\ref{sec:mst}) on the active clients of each current radius $R$. Keep the costs $w_v$ and radii $R_v$ fixed throughout the stage.
\item Make two passes through the vehicles in a fixed order, keeping clients reached in the first pass marked throughout the second. In each pass, each $u$ with $\mu_u>0$ selects its $N_u=s^4h_u$ short paths at scale $a$ (allowing repetitions) by the rule in Section~\ref{sec:choice}. Each selection reaches all still unreached active clients on the path for which $u$ is eligible. Record the first vehicle to reach each client.
\item For each client $v$ missed in both passes, we keep its outgoing edge (of cost $w_v<2a$) and remove it from the active set. In contrast, for each reached client $v$, we set $R_v^{\mathrm{new}}=r_{u,v}$ for its recorded vehicle $u$; since $u$ is eligible for $v$, we have $R_v^{\mathrm{new}}\le R_v^{\mathrm{old}}$.
\end{enumerate}
After stage $2$, we compute the MSTs once more on the remaining clients by current radius, keep all their edges, and then replace each retained edge $vo$ (of cost $\rho(v)$) by an edge to a depot $u\in D$ achieving $c(u,v)=\rho(v)$, which preserves its cost $w_v<2a$ and roots the forest at depots.

\noindent\textbf{Forest structure.} Each client has one outgoing edge. If a retained edge $vx$ points to another client $x$, then $x$ was active in the MST where $v$'s edge was retained, so $x$'s outgoing edge is retained in that same MST or in a later stage (i.e., never in an earlier stage). A directed cycle would therefore use edges retained in the same stage and, since their endpoints share the same current radius, in a single MST, which is impossible. Thus every client has a path to a depot. Moreover, $R_x=R_v$ at that moment and subsequent updates can only decrease $R_x$ (since $r_{u,x}\le R_x$), so the radii at which edges are retained are nonincreasing toward the root.

\subsection{Choosing Paths by a Weighted Sum}\label{sec:choice}

We transfer charges only between clients of the same current radius. We therefore give priority to radii where our gains have fallen behind the weighted average.

\begin{lemma}[Greedy selection]\label{lem:selection}
At each of $N$ steps we are given a finite list of vectors in $[0,A]^p$ and a weighted average of the list. Both may depend on earlier choices. We can deterministically choose one vector per step so that, in each coordinate $r$, the sum of the averages is at most the sum of the chosen entries plus $D_r$, where $D_r\ge0$ and $(\sum_r D_r)^2\le p^2NA^2$.
\end{lemma}
\begin{proof}
Start with all $D_r=0$. At each step let $\bar g$ be the current average. Choose a vector $g$ maximizing $\sum_r D_r g_r$, then update each deficit to
\[
 D'_r=\max\{0,D_r+\bar g_r-g_r\}.
\]
Since $\bar g$ is a weighted average of the candidate list and $g$ maximizes $\sum_r D_r g_r$, we have $\sum_r D_r(\bar g_r-g_r)\le0$. Since $D'_r=\max\{0,D_r+\bar g_r-g_r\}$, we have $(D'_r)^2\le(D_r+\bar g_r-g_r)^2$. As each entry lies in $[0,A]$, we also have $|\bar g_r-g_r|\le A$ for every $r$, so expanding the square gives
\[
 \sum_r(D'_r)^2
 \le\sum_r(D_r+\bar g_r-g_r)^2
 =\sum_r D_r^2+2\sum_r D_r(\bar g_r-g_r)+\sum_r(\bar g_r-g_r)^2
 \le\sum_r D_r^2+pA^2.
\]
After $N$ steps, $(\sum_rD_r)^2\le p\sum_rD_r^2\le p^2NA^2$ by Cauchy--Schwarz. Starting from $D_r=0$ and summing $D'_r-D_r\ge\bar g_r-g_r$ over the $N$ steps proves the claim for each coordinate $r$.
\end{proof}

\noindent\textbf{Applying the rule.}
Fix one pass and a vehicle $u$ with $\mu_u>0$. Each candidate path defines a vector whose entry at radius $R$ is the sum of $w_v$ over still unreached active clients $v$ with $R_v=R$ on the path for which $u$ is eligible. We index the $p$ coordinates by $R\in\{2a,4a,\ldots,T\}$, using $0$ for any radius with no contributing client; each entry is at most $A$ by Lemma~\ref{lem:exchange}. Since $\sum_{P\text{ at scale }a}w_P/\mu_u=1$, we use $w_P/\mu_u$ as the averaging weight of each path $P$ of $u$ at scale $a$ and apply Lemma~\ref{lem:selection} for $N_u=s^4h_u$ steps, keeping the path weights $w_P$ and $\mu_u$ fixed while setting the contributions of newly reached clients to $0$ in subsequent gain vectors after each choice (which preserves the upper bound $A$ by Lemma~\ref{lem:exchange}).

\smallskip\noindent
\textbf{Comparing reached and missed clients.}
At the end of the pass, split the cost $w_v$ of each still unreached client among vehicles in proportion to their lengths in its slice. For this $u$, let
\begin{description}
\item[$C_R$] be the sum of $w_v$ over clients of radius $R$ newly reached by $u$ in this pass,
\item[$M_R$] be the total share at $u$ from clients of radius $R$ still unreached at the end of the pass.
\end{description}
For each $v$ contributing to $M_R$, vehicle $u$ was eligible and $v$ remained unreached throughout the pass. Since $u$'s overlap with $v$'s slice has length at most $x_{u,v}$ and the slice has length $1/(2s)$, its share at $u$ is at most $2sx_{u,v}w_v$. By Lemma~\ref{lem:sweep}, because $v$ remains unreached at the end of the pass, it is unreached before every selection of $u$; at each of the $N_u$ steps, the total averaging weight of paths containing $v$ is $\sum_{P\ni v}w_P/\mu_u=x_{u,v}/\mu_u$, so its contribution to the average at coordinate $R$ is $(x_{u,v}/\mu_u)w_v$, which is at least $1/(2s\mu_u)$ times its share at $u$. Summing over all $v$ contributing to $M_R$ and over all $N_u$ steps shows that the sum of the averages at radius $R$ is at least $N_u M_R/(2s\mu_u)\ge s^3 M_R/2$. The sum of the selected gains at coordinate $R$ is $C_R$, because a newly reached client contributes $w_v$ at its first selection and $0$ at every later selection. Lemma~\ref{lem:selection} gives
\begin{equation}\label{eq:transfer}
 M_R\le\frac{2}{s^3}(C_R+D_R),
 \qquad \sum_R D_R\le s^2Ah_u,
\end{equation}
where the second bound uses $p^2\le h_u$, giving $(\sum_R D_R)^2\le p^2N_uA^2=p^2s^4h_uA^2\le s^4h_u^2A^2$.

\subsection{Transferring and Summing Charges}\label{sec:pass}

\begin{lemma}[Charge transfer in one pass]\label{lem:pass}
Given nonnegative charges summing to $w_v$ on each unreached client $v$ at the start of a pass, we can pay for those still unreached at the end. Each $u$ pays at most $2/s^3$ times its previous charge plus $2Ah_u/s$. If the original payers are within $\lambda R_v$ of each $v$, the new payers are within $(\lambda+2)R_v$.
\end{lemma}
\begin{proof}
We construct a new charge assignment for the clients that remain unreached at the end of the pass; the initial charges are used only to define this new assignment and are not retained separately. For each $u$ and $R$, scale the initial charges on clients counted in $C_R$ by $2/s^3$ (giving total $(2/s^3)C_R$). Reallocate these scaled amounts to the costs counted in $M_R$, retaining their original payers (using only the amount needed and discarding any surplus), and charge the shortfall $\max\{0,M_R-(2/s^3)C_R\}\le(2/s^3)D_R$ to $u$. This pays each missed $w_v$ in full since the overlaps of the vehicles' intervals partition $v$'s slice of length $1/(2s)$, so its normalized shares sum to $w_v$. Moreover, each client is newly reached at most once, so we scale each initial charge at most once. By~\eqref{eq:transfer}, the shortfalls at $u$ total at most $(2/s^3)\sum_R D_R\le 2Ah_u/s$.

If a charge moves from $x$ to $v$, then $u$ is eligible for both and $R_x=R_v=R$, and therefore $c(u,x)<r_{u,x}\le R$ and $c(u,v)<r_{u,v}\le R$. By the triangle inequality (using $c(u',x)\le\lambda R_x=\lambda R$ and $c(u,x),c(u,v)<R$), the original payer $u'$ satisfies $c(u',v)\le c(u',x)+c(x,u)+c(u,v)\le(\lambda+2)R$. Finally, any shortfall is paid by $u$ itself, which is within $R$ of $v$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:forest}]
Only retained edges contribute to $W_{u,a}$. The unreached set after the second pass is contained in the unreached set after the first; it consists exactly of the clients missed in both passes, whose current edges are retained at stage $s$. By contrast, a reached client discards its edge, so the next stage need only pay for its new edge.

We claim that before the first pass of stage $s$, we can charge each $w_v$ to vehicles within $R_v$ of $v$, with total at most $32s^4Ah_u$ at each $u$.

In the first stage, we split $w_v$ according to the normalized near half of $v$'s interval. Each payer $u$ satisfies $c(u,v)<d_v=R_v$ (Section~\ref{sec:distances}), and the fraction assigned to $u$ is at most $2x_{u,v}$. In the following sums, $P$ ranges over the short paths of $u$ at scale $a$ and $v$ ranges over the clients at scale $a$. Since all of these clients are active in the first stage, $\sum_{P\ni v}w_P=x_{u,v}$ and $\sum_P w_P=\mu_u$ (Lemma~\ref{lem:sweep}); applying Lemma~\ref{lem:exchange} to at most $p$ trees per path and using $s=s_0>p$ and $\mu_u\le h_u$, we bound the charge at $u$ by
\[
 2\sum_v x_{u,v}w_v
 =2\sum_P w_P\sum_{v\in P}w_v
 \le 2pA\mu_u\le32s^4Ah_u.
\]

In every later stage $s$, we charge each new edge leaving $v$ to the vehicle $u$ that first reached $v$ in stage $2s$; then $c(u,v)<r_{u,v}=R_v$. All clients reached by a single selected short path $P$ of $u$ share the same $r_{u,v}$ (Lemma~\ref{lem:sweep}), so they receive the same new radius $R_v$ and belong to one MST at stage $s$. Their outgoing costs sum to at most $A$ by Lemma~\ref{lem:exchange}. Since each pass at stage $2s$ selects $N_u=(2s)^4h_u$ paths (if $\mu_u>0$), the two passes at stage $2s$ made at most $2(2s)^4h_u=32s^4h_u$ selections at $u$.

For $s\ge2$, apply Lemma~\ref{lem:pass} twice, which replaces a starting charge $L$ by at most $(2/s^3)^2L+(1+2/s^3)(2Ah_u/s)$. The distance factor increases from $1$ to $3$ to $5$, and using $2/s^3\le 1/4$ (since $s\ge2$) bounds the charge at $u$ for edges retained at stage $s$ by
\[
 Ah_u\left[32s^4\left(\frac{2}{s^3}\right)^2+
 \frac{2}{s}\left(1+\frac{2}{s^3}\right)\right]
 \le Ah_u\left(\frac{128}{s^2}+\frac{3}{s}\right).
\]
Every client $v$ remaining after stage $2$ was reached in stage $2$ by some vehicle $u$ (otherwise it would have been removed in step~3); charging its final outgoing edge to that $u$ satisfies $c(u,v)<r_{u,v}=R_v\le 5R_v$. Clients first reached by a single selected path of $u$ in stage $2$ receive the same new radius and hence lie in one final MST, so Lemma~\ref{lem:exchange} bounds their final outgoing-edge cost by $A$. The $2\cdot 2^4h_u=32h_u$ selections of stage $2$ therefore bound the charge for the final trees by $32Ah_u$. Summing over the actual stages $s\in\{2,4,\ldots,s_0\}$ and extending the nonnegative terms to the infinite geometric series $\sum_{j\ge1}2^{-2j}=1/3$ and $\sum_{j\ge1}2^{-j}=1$ gives
\[
 W_{u,a}\le Ah_u\left(32+\sum_{s=2,4,\ldots}\left(\frac{128}{s^2}+\frac{3}{s}\right)\right)
 \le Ah_u\left(32+\frac{128}{3}+3\right)<80Ah_u.
\]
By Section~\ref{sec:stages}, for each client $x$ on the retained path from $v$ to its root, letting $R_x$ be its radius when its outgoing edge is retained, we have $R_x\le R_v\le d_v$, so each payer $u$ of that edge satisfies $c(u,x)\le 5R_x\le 5d_v$.
\end{proof}

\section{Client Groups and Vehicle Budgets}\label{sec:pieces}

We first form the groups described in Section~\ref{sec:distances}. For each small group, we reserve part of the forest cost. The vehicles that pay for that portion determine the fractional assignment of the group.

\subsection{Forming Groups in the Forest}\label{sec:divide}

\begin{lemma}[Groups and reserved edge costs]\label{lem:cut}
We can partition the clients at scale $a$ into groups $S$ of size at most $Q$, each visited by a path of cost at most $6a$ from a depot $z_S$. For each small group $S$, we can reserve $a/2$ units of forest cost paid by vehicles within $10d(S)$ of $z_S$. Each unit is used at most twice.
\end{lemma}
\begin{proof}
\textbf{Forming regions.}
Denote the tree depth of a vertex $x$ (its distance from the root along the forest) by $\mathrm{depth}(x)$. Every client $v$ has $\mathrm{depth}(v)\ge\rho(v)\ge a$ by the triangle inequality, and the root has depth $0$. For each $i\ge1$, we collect clients $v$ with $\mathrm{depth}(v)\in[ia,(i+1)a)$ sharing the same last ancestor $z$ with $\mathrm{depth}(z)\le(i-1)a$ on the way down from the root. Their paths from $z$ form a region, and only these clients are assigned to it.

For such a path from $z$ to $v$, its first edge leaves $z$ to a vertex of depth strictly greater than $(i-1)a$ and costs less than $2a$ (Lemma~\ref{lem:forest}), so $\mathrm{depth}(z)>(i-3)a$. Thus the path length $\mathrm{depth}(v)-\mathrm{depth}(z)$ lies in $[a,4a)$, and any two vertices in the region are at distance less than $4a+4a=8a$ by the triangle inequality. Every edge in the region for $(i,z)$ has tail $x$ with $\mathrm{depth}(x)\in((i-1)a,(i+1)a)$, i.e., $\mathrm{depth}(x)/a-1<i<\mathrm{depth}(x)/a+1$; this open interval of length $2$ permits at most two integers $i$, and for each such $i$ the ancestor $z$ is uniquely determined as the first ancestor of $x$ with depth at most $(i-1)a$.

\smallskip\noindent
\textbf{Ordering the edges.}
In each region, process its assigned clients in nondecreasing order of $d_v$. For each $v$, append all unlisted edges of its path from the common ancestor to a sequence. Let $\ell_v$ be the cumulative length just after processing $v$; then $\ell_v\ge a$ since the first client's path from $z$ has length at least $a$, and the values $\ell_v$ are nondecreasing in processing order (so the clients in each bucket $M\le\ell_v<2M$ form a consecutive block). Every edge in this prefix was added for some client $x$ processed no later than $v$ (so $d_x\le d_v$) and lies on the path from $x$ to the root; thus every paying vehicle is within $5d_x\le 5d_v$ of its tail by Lemma~\ref{lem:forest}.

\smallskip\noindent
\textbf{Making groups.}
For $M=a,2a,4a,\ldots$, put clients with $M\le\ell_v<2M$ in one bucket. When a client is processed, every previously unlisted edge on its path from $z$ is appended; hence, after the last bucket client $v'$, the prefix contains every bucket client's path from $z$, and their union is a subtree of cost at most $\ell_{v'}<2M$. We then double this subtree and mark one visit to each bucket client on the resulting walk of length less than $4M$.

In each interval $[4aj,4a(j+1))$ of the walk, $j\ge0$, take consecutive groups of $Q$ marks and one last group if marks remain. Let $v_S$ be the first client of $S$ in walk order and let $z_S\in D$ minimize $c(z_S,v_S)$. Hence, joining $z_S$ to $v_S$ (at cost $\rho(v_S)<2a$) and shortcutting through the remaining clients of $S$ along the segment of $[4aj,4a(j+1))$ (at cost at most $4a$) yields a path of cost at most $\rho(v_S)+4a<6a=g_S$.

\smallskip\noindent
\textbf{Paying for small groups.}
A group with $m_S=Q$ satisfies $m_Sd(S)\ge 2Qa>Qa$ (as $d(S)\ge2a$) and is therefore large. Only the last group in each interval may be small. Since the walk has length less than $4M=4a(M/a)$ and $M/a$ is an integer, only intervals $[4aj,4a(j+1))$ with $0\le j<M/a$ can contain marks, so at most $M/a$ intervals are nonempty. To do so, we place the edges end to end in processing order and reserve, from $(M/2,M]$, a disjoint portion of length $a/2$ for each small group in the bucket (Figure~\ref{fig:bucket}); this fits because the required length is at most $(M/a)(a/2)=M/2$.

Let $v$ be the first client of this bucket in the order by $d_v$. Then $\ell_v\ge M$ and $d_v\le d(S)$ for every group $S$ in the bucket. Because $M\le\ell_v$, we have $(M/2,M]\subseteq[0,\ell_v]$ even if the preceding bucket is empty, so every edge overlapping $(M/2,M]$ lies in $v$'s prefix. For a reserved edge with tail $x$ and any paying vehicle $u$, we have $c(u,x)\le 5d_v\le 5d(S)$ (by Lemma~\ref{lem:forest} and $d_v\le d(S)$), $c(x,v_S)\le 8a$ (since both lie in the region), and $c(v_S,z_S)=\rho(v_S)<2a$. By the triangle inequality and $d(S)\ge2a$, $c(u,z_S)\le c(u,x)+c(x,v_S)+c(v_S,z_S)\le 5d(S)+10a\le 10d(S)$. Consecutive bucket values differ by a factor of $2$, so their reserved intervals $(M/2,M]$ are disjoint and each unit of forest cost is used at most once per region. Since each edge belongs to at most two regions, each unit is used at most twice overall.
\end{proof}

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small,inner sep=1pt]
  \node at (62,54) {A region};
  \foreach \i/\x in {1/6,2/34,3/62,4/90,5/118}{
    \draw[black!75] (62,37)--(\x,0);
    \draw[black,fill=white] (\x,0) circle (2.2pt);
    \node at (\x,-10) {$v_{\i}$};
  }
  \foreach \x in {90,118}{\fill[sea] (\x,0) circle (2.6pt);}
  \fill[black] (59.5,34.5) rectangle (64.5,39.5);
  \node at (75,38) {$z$};
  \draw[black!50] (140,-12)--(140,54);
  \begin{scope}[shift={(164pt,0pt)}]
    \node at (127.5,54) {Edges in processing order};
    \fill[black!4] (0,0) rectangle (255,19);
    \fill[ochre!18] (102,0) rectangle (204,19);
    \draw[black!70] (0,0) rectangle (255,19);
    \foreach \x in {51,102,153,204}{\draw[black!70] (\x,0)--(\x,19);}
    \foreach \x/\i in {25.5/1,76.5/2,127.5/3,178.5/4,229.5/5}{\node at (\x,9.5) {$e_{\i}$};}
    \foreach \x/\n in {0/0,51/a,102/2a,153/3a,204/4a,255/5a}{
      \draw[black!60] (\x,0)--(\x,-3);
      \node at (\x,-10) {$\n$};
    }
    \draw[ochre,line width=.9pt] (102,22)--(102,25)--(204,25)--(204,22);
    \node at (153,34) {Available for $M=4a$};
    \foreach \x in {204,255}{\fill[sea] (\x,0) circle (2.6pt);}
  \end{scope}
\end{tikzpicture}
\caption{Each edge $e_j=zv_j$ has length $a$, so $\ell_{v_j}=ja$. The bucket $M=4a$ contains $v_4$ and $v_5$ (solid dots). Its segment $(2a,4a]$ includes $e_3$, even though $v_3$ belongs to an earlier bucket.}
\label{fig:bucket}
\end{figure}

\subsection{Assigning Groups to Vehicles}\label{sec:assignment}

\begin{lemma}[Fractional assignment of groups]\label{lem:budget}
The groups admit a fractional assignment $y_{u,S}$ to vehicles with $\sum_u y_{u,S}=1$, with $c(u,z_S)\le H=10T$ on its support, and with $B_u\le 2^{20}T$ in~\eqref{eq:budget} for every vehicle.
\end{lemma}
\begin{proof}
For this proof, let $\phi_{u,v}$ be the weight of $u$ in the normalized far half of $v$'s interval, so $\sum_u\phi_{u,v}=1$ and $0\le\phi_{u,v}\le2x_{u,v}$. For a large group $S$, set $y_{u,S}=m_S^{-1}\sum_{v\in S}\phi_{u,v}$ (hence $\sum_u y_{u,S}=1$). Whenever $\phi_{u,v}>0$, we have $c(u,v)\ge d_v/2\ge d(S)/2$ and $m_Sd(S)\ge Qa$, so $a\le 2(m_S/Q)c(u,v)$; moreover, $c(u,v)\le T/2$, $a\le T/2$, and $c(v,z_S)\le g_S=6a$ (since the group path starts at $z_S$, visits $v$, and has cost at most $g_S$), giving
\[
 c(u,z_S)\le c(u,v)+6a\le 3.5T<H.
\]
Thus, if $y_{u,S}>0$, then $\phi_{u,v}>0$ for some $v\in S$ and hence $c(u,z_S)<H$.
Since $2g_S=12a$, $m_S\le Q$, and $a\le 2(m_S/Q)c(u,v)$, we have $2g_S+(m_S/Q)c(u,z_S)\le 12a+(m_S/Q)(c(u,v)+6a)\le 18a+(m_S/Q)c(u,v)\le37(m_S/Q)c(u,v)$.
Multiplying by $\phi_{u,v}/m_S$ and summing over $v\in S$ yields $y_{u,S}(2g_S+\frac{m_S}{Q}c(u,z_S))\le\frac{37}{Q}\sum_{v\in S}\phi_{u,v}c(u,v)$. Using $\phi_{u,v}\le2x_{u,v}$, summing over the pairwise disjoint large groups, and using $\frac{2}{Q}\sum_{v\in J}c(u,v)x_{u,v}\le T$ in~\eqref{lp:routing} gives
\[
 \sum_{S\text{ large}}y_{u,S}\left(2g_S+\frac{m_S}{Q}c(u,z_S)\right)
 \le \frac{74}{Q}\sum_v x_{u,v}c(u,v)\le37T.
\]

For a small group $S$, consider each reserved portion of positive length on an edge $e$ (so $c(e)>0$), and assign that length to the payers of $e$ in the same proportions as their charges on $e$. Combining these portions across the $a/2$ reserved units defines the fraction $y_{u,S}$ paid by $u$ (so $\sum_u y_{u,S}=1$, as the charges cover the reserved cost). Lemma~\ref{lem:cut} gives $c(u,z_S)\le10d(S)\le H$ on the support. Since $m_S d(S)<Qa$ and $g_S=6a$, we have $2g_S+\frac{m_S}{Q}c(u,z_S)\le 12a+\frac{m_S}{Q}(10d(S))<22a$. Moreover, vehicle $u$ pays $(a/2)y_{u,S}$ units of reserved cost for each small group $S$, and each unit of forest cost is used at most twice (Lemma~\ref{lem:cut}), so $\frac{a}{2}\sum_{S\text{ small at scale }a}y_{u,S}\le 2W_{u,a}$, i.e.,
\[
 \sum_{S\text{ small at scale }a} y_{u,S}\le\frac{4W_{u,a}}a.
\] By Lemma~\ref{lem:forest} and~\eqref{eq:allowance}, $\sum_a W_{u,a}\le 80\cdot3\sum_a a h_{u,a}\le240\cdot35T$. Hence
\[
 B_u\le37T+88\sum_a W_{u,a}
 \le (37+88\cdot240\cdot35)T\le 2^{20}T.
\]
\end{proof}

\section{From Groups to Trips}\label{sec:trips}

The budget $B_u$ in~\eqref{eq:budget} pays only a fraction $m_S/Q$ of the distance from $u$ to $z_S$. To pay for the entire journey, we combine groups with the same $z_S$ into batches and use the fractional assignment of one batch to pay for the next. Each batch will fit on a single trip.

\subsection{Forming Batches at Each Depot}\label{sec:dispatch}

Give each group $S$ weight $\beta_S=\max\{m_S/Q,g_S/H\}>0$ (so $g_S/\beta_S$ is well defined). For a batch $K$, write $\beta(K)=\sum_{S\in K}\beta_S$. If $\beta(K)\le1$, then $\sum_{S\in K}m_S\le Q\beta(K)\le Q$ and $\sum_{S\in K}g_S\le H\beta(K)\le H$, so the batch has demand at most $Q$ and total path cost at most $H$.

At each depot $z$, consider the groups with $z_S=z$. Set aside each group of weight at least $1/2$ as a separate batch. We then order the remaining groups by nonincreasing $g_S/\beta_S$. This puts groups with higher path cost per unit weight first, so they can pay for the paths in the next batch. In this order, we end a batch as soon as its weight reaches $1/2$, and we put any leftover groups in a final batch.

Whenever a batch $K$ reaches weight $1/2$ upon adding a group $S$ with $\beta_S<1/2$, we have $\beta(K\setminus\{S\})<1/2$ and thus $\beta(K)<1$. Every batch in the ordered sequence except possibly its last has weight at least $1/2$, and every set-aside batch also has weight at least $1/2$. Each set-aside batch $\{S\}$ satisfies $\beta_S=\max\{m_S/Q,g_S/H\}\le1$ since $m_S\le Q$ and $g_S=6a\le 3T<H$ (as $a=T2^{-p}\le T/2$). Thus a vehicle based at $u$ can serve any batch $K$ in one trip. It loads the entire demand of the batch at $u$, travels to $z$, traverses each group path (which starts at $z_S=z$) in both directions without reloading, and returns to $u$; any intermediate visits to depots and repeated visits to clients can be shortcut without increasing the trip cost. Since $\sum_{S\in K}g_S\le H\beta(K)\le H$, the actual trip cost is at most
\[
 t_{u,K}:=2c(u,z)+2\sum_{S\in K}g_S\le4H\qquad\text{if }c(u,z)\le H.
\]

\begin{lemma}[Fractional assignment of batches]\label{lem:trips}
The batches admit a fractional assignment to vehicles of cost at most $4B_u+2H$ per vehicle $u$, using only pairs with $c(u,z)\le H$.
\end{lemma}
\begin{proof}
At each $z$, we assign the first batch of the ordered sequence, if any, to the vehicle based at $z$. Since $c(z,z)=0$ and $\beta(K)\le1$, this costs $t_{z,K}=2\sum_{S\in K}g_S\le 2H$. Each depot has at most one first batch in its ordered sequence, so its vehicle receives at most $2H$ from these first-batch assignments.

For every other batch $K$, let $I=K$ if $K$ was set aside, and let $I$ be the preceding batch if $K$ belongs to the sequence. In both cases $\beta(I)\ge1/2$ (since every non-final batch in the sequence, as well as every set-aside batch, has weight at least $1/2$). Set
\[
 \xi_{u,K}=\frac{1}{\beta(I)}\sum_{S\in I}\beta_S y_{u,S}.
\]
We have $\sum_{u\in D}\xi_{u,K}=\frac{1}{\beta(I)}\sum_{S\in I}\beta_S\sum_{u\in D}y_{u,S}=1$, and if $\xi_{u,K}>0$ then $y_{u,S}>0$ for some $S\in I$, so $c(u,z)=c(u,z_S)\le H$ (Lemma~\ref{lem:budget}). If $K=\{S\}$ is set aside, then $I=K=\{S\}$ and $\xi_{u,K}=y_{u,S}$.

If $I$ precedes $K$ in the ordered sequence, then $g_S/\beta_S\ge g_{S'}/\beta_{S'}$ for every $S\in I$ and $S'\in K$, so $g_{S'}\le\beta_{S'}(g_S/\beta_S)$; for a set-aside batch, $I=K=\{S\}$ and equality holds. Summing over $S'\in K$ and using $\beta(K)\le1$ yields
\[
 \sum_{S'\in K}g_{S'}\le\beta(K)\frac{g_S}{\beta_S}\le\frac{g_S}{\beta_S}.
\]
For $y_{u,S}>0$, we have $c(u,z)\le H$; combined with $\beta_S=\max\{m_S/Q,g_S/H\}\le m_S/Q+g_S/H$, this yields $\beta_S c(u,z)\le(m_S/Q)c(u,z)+g_S$. Hence
\[
 \beta_S t_{u,K}\le 2\beta_S c(u,z)+2g_S
 \le 2\left(2g_S+\frac{m_S}{Q}c(u,z)\right).
\]
We then multiply by $y_{u,S}$, sum over $S\in I$, and divide by $\beta(I)\ge1/2$ to obtain $\xi_{u,K}t_{u,K}=\frac{1}{\beta(I)}\sum_{S\in I}y_{u,S}\beta_S t_{u,K}\le 4\sum_{S\in I}y_{u,S}(2g_S+\frac{m_S}{Q}c(u,z_S))$. A set-aside batch serves as $I$ only for itself, while a batch in the ordered sequence serves as $I$ only for its successor (if one exists); thus each batch contributes to the bound at most once and the groups $S$ are partitioned into batches. Summing over all non-first batches $K$ gives at most $4B_u$ plus at most $2H$ for the first batch at $u$.
\end{proof}

\subsection{Matching Batches to Vehicles}\label{sec:rounding}

We recall the matching argument of \citet[Theorem~2.1]{journal:shmoys:MP:93}.

\begin{lemma}[Shmoys--Tardos rounding]\label{lem:matching}
Given fractional job assignments $\xi_{i,j}\ge0$, $\sum_i\xi_{i,j}=1$, with costs $t_{i,j}\ge0$, one can assign each job to a single machine in its support in polynomial time. On each machine $i$, all but at most one assigned job have total cost at most $\sum_j\xi_{i,j}t_{i,j}$.
\end{lemma}
\begin{proof}
At each machine, we order the fractions by nonincreasing cost, place them consecutively in unit slots (splitting at slot boundaries), and assign each job--slot edge the fraction of that job placed in the slot. Every job $j$ has total incident weight $\sum_i\xi_{i,j}=1$, and every slot has total incident weight at most $1$; thus these weights form a fractional matching of jobs to slots covering all jobs. By integrality of bipartite matching, there exists an integral matching covering all jobs using only these edges. Since a job--slot edge on machine $i$ exists only when $\xi_{i,j}>0$, the induced assignment stays in the support of $\xi$. Because fractions are placed in nonincreasing order of $t_{i,j}$, every job fraction in slot $r-1$ of machine $i$ has cost at least $t_{i,j}$ for a job $j$ matched to slot $r\ge2$. Since slot $r-1$ is full (total fraction $1$), its fractional cost is at least $1\cdot t_{i,j}=t_{i,j}$. As these preceding slots are distinct across all matched jobs with $r\ge2$, their fractional costs sum to at most $\sum_j\xi_{i,j}t_{i,j}$.
\end{proof}

\begin{theorem}[LP-relative rounding]\label{thm:unit}
Suppose each client has unit demand and each depot has one vehicle. For every candidate threshold $\tau$, any rational feasible solution $(x,z,T)$ of~\eqref{lp:routing} can be rounded deterministically in polynomial time to a feasible schedule of makespan at most $2^{23} T$.
\end{theorem}
\begin{proof}
We apply Lemma~\ref{lem:matching} to the fractional assignment of Lemma~\ref{lem:trips}, with batches as jobs and vehicles as machines. Each batch $K$ gives one capacity-feasible trip from its assigned vehicle's depot (as $\beta(K)\le1$ implies $\sum_{S\in K}m_S\le Q$ by Section~\ref{sec:dispatch}). Since the groups partition $J$ (Lemma~\ref{lem:cut}), each client belongs to exactly one batch. Adding at most $4H$ for the extra batch (Lemma~\ref{lem:matching}, since $t_{u,K}\le 4H$) to the fractional bound $4B_u+2H$ (Lemma~\ref{lem:trips}) and using Lemma~\ref{lem:budget} with $H=10T$ gives makespan at most
\begin{equation}\label{eq:unit}
 4\max_u B_u+6H
 \le(4\cdot 2^{20}+60)T\le 2^{23} T.
\end{equation}

\smallskip\noindent
\textbf{Running time.} We process only nonempty scales, so for each processed scale $a=T2^{-p}$ some $v\in J$ satisfies $a\le\rho(v)<2a$. Hence $p=\ceil{\log_2(T/\rho(v))}<1+\log_2(T/\rho(v))$, which bounds $p$ by the encoding lengths of the instance and LP solution. Each tree in Lemma~\ref{lem:lp} has at most $n$ marked visits and hence gives at most $n$ paths; since the tree probabilities sum to $1$, we have $\mu_u\le\sum_a\mu_{u,a}\le n$. Thus $s_0\le2p$, $h_u=\ceil{\mu_u}+p^2\le n+p^2$, and $N_u=s^4h_u\le s_0^4(n+p^2)$ are polynomially bounded. Each deficit sums at most $N_u$ differences of rational gains and averages. In Lemma~\ref{lem:pass}, we match charges to costs in order, splitting as needed. Because each stage starts anew and transfers charges only twice, all of these operations use polynomial bit length. The remaining steps use sorting, tree algorithms and bipartite matching.
\end{proof}

Choosing a solution of value $T^*$ gives makespan at most $2^{23} T^*\le 2^{23}\OPT$ by Lemma~\ref{lem:lp}.

\section{General Fleet Sizes and Client Demands}\label{sec:demands}
Let $\Gamma=2^{23}$ as in Theorem~\ref{thm:unit}. We represent repeated trips by their multiplicities and group vehicles with identical trip lists at the same depot. This gives a compact schedule even when demands or fleet sizes are large.

Let $n_0$ be the number of clients before removing zero-distance clients. As before, we first remove every client $v\in J$ with $\min_{u\in D}c(u,v)=0$. One vehicle at a depot $u\in D$ with $c(u,v)=0$ can serve $v$ for free in a single trip if $q_v\le Q$, or in $\ceil{q_v/Q}$ trips if $q_v>Q$ and splitting is allowed. We stop if $J=\emptyset$ afterward; otherwise write $n=|J|$ for the number of remaining clients.

\subsection{Unit Demands with Arbitrary Fleet Sizes}\label{sec:fleet}
For unit demands, replace each depot $u$ by $\min\{f_u,n\}$ co-located depots with one vehicle each. This preserves the optimum: any schedule for the copied depots maps back by assigning their vehicles to distinct original vehicles at $u$, and conversely, by Section~\ref{sec:preliminaries}, some optimal solution serves each client on one trip and, after discarding empty trips, thus uses at most $n$ trips (hence at most $n$ vehicles, which map to the $\min\{f_u,n\}$ copies at $u$). The resulting instance has at most $kn$ depots. Theorem~\ref{thm:unit} and Lemma~\ref{lem:lp} give a $\Gamma$-approximation.

\subsection{Demands Bounded by the Vehicle Capacity}\label{sec:bounded}
We replace each client by co-located unit-demand clients. To keep their number polynomial, we round up in units of $Q/(2n)$. The main step is to reunite each client's copies on a single trip.

\begin{lemma}[Reduction to unit demands]\label{lem:bounded}
If $q_v\le Q$ for every client $v$, there exists a deterministic polynomial-time algorithm that serves each client by a single trip and has makespan at most $3\Gamma\OPT_{\rm split}$.
\end{lemma}
\begin{proof}
For each client $v$, introduce $m_v=\ceil{2nq_v/Q}$ co-located unit-demand clients, and let the capacity of each vehicle in the resulting instance be $3n$. Since $q_v\le Q$, we have $m_v=\ceil{2nq_v/Q}\le2n$, so the resulting instance has $\sum_{v\in J}m_v\le2n^2$ clients.

We first observe that the new optimum is at most $\OPT_{\rm split}$. Indeed, consider an optimal splittable solution, and let $b_{P,v}$ be the amount trip $P$ delivers to $v$ (so $\sum_P b_{P,v}=q_v$ for each $v\in J$ and $\sum_{v\in J}b_{P,v}\le Q$ for each trip $P$). Allow $P$ to serve up to $\ceil{2nb_{P,v}/Q}$ copies of $v$. These bounds satisfy $\sum_P\ceil{2nb_{P,v}/Q}\ge\ceil{2n(\sum_P b_{P,v})/Q}=\ceil{2nq_v/Q}=m_v$ for each $v\in J$, and $\sum_{v\in J}\ceil{2nb_{P,v}/Q}\le\sum_{v\in J}(2nb_{P,v}/Q+1)=(2n/Q)\sum_{v\in J}b_{P,v}+n\le3n$ for each trip $P$ (since $\sum_{v\in J}b_{P,v}\le Q$ and $|J|=n$). Since $\ceil{2nb_{P,v}/Q}=0$ whenever $b_{P,v}=0$, copies of $v$ are placed only on trips that already visit $v$; together with the capacity bounds above, this places all copies on the original trips at no extra cost.

We then apply the algorithm of Section~\ref{sec:fleet} to obtain a schedule of makespan at most $\Gamma\OPT_{\rm split}$, and we assign each original client $v$ fractionally to trips in proportion to the numbers of its copies served on them. Since $m_v=\ceil{2nq_v/Q}\ge 2nq_v/Q$, each copy represents demand $q_v/m_v\le Q/(2n)$; as each trip serves at most $3n$ copies, it receives fractional demand at most $3n\cdot Q/(2n)=3Q/2$.

We next apply Lemma~\ref{lem:matching}, with the original clients as jobs, the trips as machines, and job costs equal to the original client demands $q_v$. By Lemma~\ref{lem:matching}, each client $v\in J$ is assigned to a trip $P$ in its support, i.e., a trip serving at least one copy of $v$ (and therefore visiting $v$'s location). Except for at most one assigned client on each trip, the total assigned demand on a trip is at most $3Q/2$. We set this exceptional client aside if one exists, and for the remaining clients, we start with singleton sets and repeatedly merge any two sets whose combined demand is at most $Q$. If at least three sets remained, pick any three sets $S_1,S_2,S_3$ with demands $q(S_1),q(S_2),q(S_3)$; then $q(S_1)+q(S_2)>Q$, $q(S_2)+q(S_3)>Q$, and $q(S_1)+q(S_3)>Q$; summing gives $2(q(S_1)+q(S_2)+q(S_3))>3Q$, contradicting $q(S_1)+q(S_2)+q(S_3)\le 3Q/2$. Thus, at most two sets remain. Each of them has demand at most $Q$ and can be served at no greater cost (by the triangle inequality) by shortcutting the original trip of capacity $3n$ to visit only its assigned clients. The one excluded client, if any, can also be served by one such trip since $q_v\le Q$.

Each trip $P$ of the unit-demand schedule is thus replaced by at most three trips of capacity $Q$ from the same depot, each of cost at most $c(P)$, giving total cost at most $3c(P)$ and increasing each vehicle's total cost by a factor of at most $3$. This gives the claimed bound in polynomial time.
\end{proof}

\subsection{Arbitrary Splittable Demands}\label{sec:split}
We first use direct trips to reduce each demand below $kQ$. We can then split it into at most $k$ parts and apply Lemma~\ref{lem:bounded}.

\paragraph{Choosing depots for direct trips.}
Let $d_{u,v}=2c(u,v)$ be the cost of a direct trip, and let $Y_{u,v}$ denote the demand assigned from $u$ to $v$ in units of $Q$. Solve the following LP for each $\tau\in\{d_{u,v}:u\in D,\ v\in J\}$.
\begin{equation}\label{lp:direct}
\begin{alignedat}{2}
 \min\quad & T' &\quad&\\
 \text{s.t.}\quad &\sum_{u\in D}Y_{u,v}=q_v/Q && \forall\, v\in J,\\
 &\sum_{v\in J}d_{u,v}Y_{u,v}\le f_u T' && \forall\, u\in D,\\
 &Y_{u,v}=0 && \forall\, u\in D,\ v\in J:\ d_{u,v}>\tau,\\
 &Y\ge0,\qquad T'\ge\tau. &&
\end{alignedat}
\end{equation}
Choose a solution of minimum value $T'$ over all feasible thresholds. We have $T'\le\OPT_{\rm split}$. Indeed, in an optimal splittable solution, let $b_{P,v}$ be the amount trip $P$ delivers to $v$. For a trip $P$ from $u$, we have $d_{u,v}\le c(P)$ whenever $b_{P,v}>0$ and $\sum_{v\in J}b_{P,v}\le Q$, so $\sum_{v\in J}d_{u,v}b_{P,v}/Q\le c(P)$. Set $Y_{u,v}=\sum_{P\text{ from }u}b_{P,v}/Q$; then $\sum_{u\in D}Y_{u,v}=(\sum_P b_{P,v})/Q=q_v/Q$ for every $v\in J$. Take $\tau=\max\{d_{u,v}:Y_{u,v}>0\}\le\OPT_{\rm split}$. Summing the trip bounds over all trips from $u$ gives $\sum_{v\in J}d_{u,v}Y_{u,v}\le f_u\OPT_{\rm split}$, so $(Y,\OPT_{\rm split})$ is feasible for~\eqref{lp:direct}.

\paragraph{Balancing direct trips.}
We send $\floor{Y_{u,v}}$ full trips from $u$ to $v$; for each $v\in J$, the total quantity sent is $Q\sum_{u\in D}\floor{Y_{u,v}}\le Q\sum_{u\in D}Y_{u,v}=q_v$. At $u$, the trips have total cost $\sum_{v\in J}d_{u,v}\floor{Y_{u,v}}\le\sum_{v\in J}d_{u,v}Y_{u,v}\le f_uT'$. Whenever $\floor{Y_{u,v}}>0$, we have $Y_{u,v}>0$, so the threshold constraint gives $d_{u,v}\le\tau\le T'$; thus every dispatched direct trip has cost at most $T'$. We assign them cyclically to the $f_u$ vehicles in nonincreasing order of cost, writing $t_1\ge t_2\ge\cdots$ for the ordered costs (padded with zeros). Then vehicle $1$ has the largest load $\sum_{h\ge0}t_{hf_u+1}$ and vehicle $f_u$ has the smallest load $\sum_{h\ge0}t_{(h+1)f_u}$. Since $t_{(h+1)f_u}\ge t_{(h+1)f_u+1}$ for every $h\ge0$, their difference is at most
\[
  \sum_{h\ge0}(t_{hf_u+1}-t_{(h+1)f_u})
  \le\sum_{h\ge0}(t_{hf_u+1}-t_{(h+1)f_u+1})=t_1\le T'.
\]
Since the $f_u$ vehicles have total load at most $f_uT'$, their average load (and hence the smallest load) is at most $T'$; adding the load gap bound $T'$ yields maximum load at most $2T'\le2\OPT_{\rm split}$.

We implement the cyclic assignment in blocks. For $m=\floor{Y_{u,v}}$ identical trips, give each vehicle $\floor{m/f_u}$ copies and, continuing cyclically from the current vehicle index, give the next $m\bmod f_u$ vehicles (wrapping around modulo $f_u$) one extra copy each. These vehicles form at most two intervals of indices.

\paragraph{Serving the residual demand.}
Since $\sum_{u\in D}Y_{u,v}=q_v/Q$, $Y_{u,v}-\floor{Y_{u,v}}<1$, and $|D|=k$, client $v$ has residual demand
\[
 q'_v=q_v-Q\sum_{u\in D}\floor{Y_{u,v}}
     =Q\sum_{u\in D}\bigl(Y_{u,v}-\floor{Y_{u,v}}\bigr)<kQ.
\]
The first expression shows that $q'_v\in\mathbb{Z}$ (as $q_v,Q\in\mathbb{Z}_{>0}$), and the second shows that $q'_v\ge0$ (as $Y_{u,v}-\floor{Y_{u,v}}\ge0$). For each $v$ with $q'_v>0$, we create $\ceil{q'_v/Q}\le k$ co-located clients and give each demand $Q$ except for the last, whose demand is $q'_v-(\ceil{q'_v/Q}-1)Q\in(0,Q]$. Let $\OPT_{\rm res}$ denote the splittable optimum of the residual instance; we have $\OPT_{\rm res}\le\OPT_{\rm split}$. Indeed, since $q'_v\le q_v$, an optimal splittable solution delivers at least $q'_v$ to $v$, and we may retain deliveries totaling $q'_v$ and distribute them among the copies (whose demands sum to $q'_v$) without increasing any trip's load or cost.

If residual demand remains, append the trips given by Lemma~\ref{lem:bounded} for the residual instance (of makespan at most $3\Gamma\OPT_{\rm res}\le 3\Gamma\OPT_{\rm split}$) to the same vehicles' schedules (of direct-trip load at most $2\OPT_{\rm split}$). This gives makespan at most $(3\Gamma+2)\OPT_{\rm split}$. The residual instance has $\sum_{v\in J:\,q'_v>0}\ceil{q'_v/Q}\le kn$ clients, and Lemma~\ref{lem:bounded} serves each on a single trip, so at most $kn$ vehicles are used for residual trips (and at most $n_0$ vehicles for zero-cost trips, one per removed client). At each depot $u$, the $n$ direct-trip blocks create at most $2n$ extra-allocation intervals; cut the vehicle index range at their boundaries and isolate each vehicle used for residual or zero-cost trips. There are polynomially many cuts, and all vehicles in each resulting interval have identical trip lists, giving a polynomial-size description.

\section{Conclusion}
We obtained a deterministic constant-factor approximation for the makespan MD-CVRP with a common capacity and multiple trips per vehicle. 
For unit demands and one vehicle per depot, the guarantee holds for every feasible solution of the routing LP. Beyond improving the approximation constant, a natural direction for future work is to investigate whether constant-factor approximations remain achievable for the MD-CVRP with nonuniform vehicle speeds and capacities, under both the total travel time and makespan objectives.

\section*{Acknowledgement}
OpenAI's ChatGPT was used for research exploration, proof checking, and manuscript preparation. GPT-6.2 Astra derived the initial constant-factor approximation. We then used GPT-6.3 Astra to simplify its proof. We independently verified the results, reorganized the paper's structure, rewrote the manuscript, and take full responsibility for its content.


\begin{thebibliography}{}

\bibitem[Altinkemer and Gavish, 1987]{journal:altinkemer:ORL:87}
Altinkemer, K. and Gavish, B. (1987).
\newblock Heuristics for unequal weight delivery problems with a fixed error guarantee.
\newblock {\em Oper. Res. Lett.}, 6(4):149--158.

\bibitem[Blauth et~al., 2023]{journal:blauth:MP:23}
Blauth, J., Traub, V., and Vygen, J. (2023).
\newblock Improving the approximation ratio for capacitated vehicle routing.
\newblock {\em Math. Program.}, 197(2):451--497.

\bibitem[Cattaruzza et~al., 2016]{journal:cattaruzza:FOUROR:16}
Cattaruzza, D., Absi, N., and Feillet, D. (2016).
\newblock Vehicle routing problems with multiple trips.
\newblock {\em 4OR-Q. J. Oper. Res.}, 14(3):223--259.

\bibitem[Chekuri and Kumar, 2004]{conference:chekuri:APPROX:04}
Chekuri, C. and Kumar, A. (2004).
\newblock Maximum coverage problem with group budget constraints and applications.
\newblock In {\em Proc. Int. Workshop Approx. Algorithms Comb. Optim. Prob. (APPROX)}, pages 72--83.

\bibitem[Ebert and Weismantel, 2026]{misc:ebert:arXiv:26}
Ebert, D. and Weismantel, L. (2026).
\newblock Improved approximation for unsplittable {CVRP} via a greedy approach.
\newblock arXiv:2609.16910.

\bibitem[Even et~al., 2004]{journal:even:ORL:04}
Even, G., Garg, N., K{\"o}nemann, J., Ravi, R., and Sinha, A. (2004).
\newblock Min--max tree covers of graphs.
\newblock {\em Oper. Res. Lett.}, 32(4):309--315.

\bibitem[Friggstad and M{\"o}mke, 2025]{misc:friggstad:arXiv:25}
Friggstad, Z. and M{\"o}mke, T. (2025).
\newblock Approximating multiple-depot capacitated vehicle routing via {LP} rounding.
\newblock arXiv:2510.05321.

\bibitem[Friggstad et~al., 2026]{journal:friggstad:MOR:26}
Friggstad, Z., Mousavi, R., Rahgoshay, M., and Salavatipour, M.~R. (2026).
\newblock Improved approximations for a {CVRP} with unsplittable demands.
\newblock {\em Math. Oper. Res.}, 51(4):2827--2837.

\bibitem[G{\o}rtz et~al., 2016]{journal:gortz:MOR:16}
G{\o}rtz, I.~L., Molinaro, M., Nagarajan, V., and Ravi, R. (2016).
\newblock Capacitated vehicle routing with nonuniform speeds.
\newblock {\em Math. Oper. Res.}, 41(1):318--331.

\bibitem[Haimovich and Kan, 1985]{journal:haimovich:MOR:85}
Haimovich, M. and Kan, A. H. G.~R. (1985).
\newblock Bounds and heuristics for capacitated routing problems.
\newblock {\em Math. Oper. Res.}, 10(4):527--542.

\bibitem[Harks et~al., 2013]{journal:harks:TS:13}
Harks, T., K{\"o}nig, F.~G., and Matuschke, J. (2013).
\newblock Approximation algorithms for capacitated location routing.
\newblock {\em Transp. Sci.}, 47(1):3--22.

\bibitem[Li and Simchi-Levi, 1990]{journal:li:ORSAJC:90}
Li, C.-L. and Simchi-Levi, D. (1990).
\newblock Worst-case analysis of heuristics for multidepot capacitated vehicle routing problems.
\newblock {\em ORSA J. Comput.}, 2(1):64--73.

\bibitem[Li, 2026]{misc:li:arXiv:26}
Li, H. (2026).
\newblock Improved approximations for vehicle routing with nonuniform speeds.
\newblock arXiv:2610.12195.

\bibitem[Martin and Salavatipour, 2018]{journal:martin:ALGO:18}
Martin, C.~S. and Salavatipour, M.~R. (2018).
\newblock Minimizing latency of capacitated {$k$}-tours.
\newblock {\em Algorithmica}, 80(8):2492--2511.

\bibitem[Post and Swamy, 2015]{conference:post:SODA:15}
Post, I. and Swamy, C. (2015).
\newblock Linear-programming based approximation algorithms for multi-vehicle minimum latency problems.
\newblock In {\em Proc. ACM-SIAM Symp. Discrete Algorithms (SODA)}, pages 512--531.

\bibitem[Schrijver, 2003]{book:schrijver:BOOK:03}
Schrijver, A. (2003).
\newblock {\em Combinatorial Optimization: {P}olyhedra and Efficiency}.
\newblock Springer.

\bibitem[Shmoys and Tardos, 1993]{journal:shmoys:MP:93}
Shmoys, D.~B. and Tardos, {\'{E}}. (1993).
\newblock An approximation algorithm for the generalized assignment problem.
\newblock {\em Math. Program.}, 62(3):461--474.

\bibitem[Toth and Vigo, 2014]{book:toth:BOOK:14}
Toth, P. and Vigo, D. (2014).
\newblock {\em Vehicle {R}outing: {P}roblems, {M}ethods, and {A}pplications}.
\newblock Society for Industrial and Applied Mathematics, 2nd edition.

\bibitem[Wang, 2026]{misc:wang:arXiv:26}
Wang, Z. (2026).
\newblock Improved approximation for unsplittable capacitated vehicle routing using quota trees.
\newblock arXiv:2610.28501.

\bibitem[Zhao and Xiao, 2025]{journal:zhao:TCS:25}
Zhao, J. and Xiao, M. (2025).
\newblock Multidepot capacitated vehicle routing with improved approximation guarantees.
\newblock {\em Theor. Comput. Sci.}, 1043:115265.

\bibitem[Zhao and Xiao, 2026a]{misc:zhao:arXiv:26c}
Zhao, J. and Xiao, M. (2026a).
\newblock Approximating unsplittable capacitated vehicle routing: {A}nalysis via factor-revealing {LP}s.
\newblock arXiv:2601.21660.

\bibitem[Zhao and Xiao, 2026b]{misc:zhao:arXiv:26d}
Zhao, J. and Xiao, M. (2026b).
\newblock Tight approximations for fixed-order vehicle routing with stochastic demands.
\newblock arXiv:2610.16802.

\end{thebibliography}
\end{document}